\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{fancyvrb}
\usepackage{microtype}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
  pdftitle={Unique Fibonacci-Sum Permutations: Proof of Hajnal's Conjecture and Reshetnikov's Floor Formula},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05A05, 11B39, 05C70, 68V20},
  pdfkeywords={Fibonacci numbers, Lucas numbers, Layman permutations, unique perfect matchings, Lean 4 formalization}
]{hyperref}
\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\ouropen@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\ouropen@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\ouropen@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\ouropen@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\ouropen@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\ouropen@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\ouropen@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}{\par\medskip\noindent\ignorespaces}{\par\medskip}

\newcommand{\hcstoprule}{\toprule}
\newcommand{\hcsbottomrule}{\bottomrule}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\N}{\mathbb{N}}

\newcommand{\ext}{\operatorname{ext}}

\title[Unique Fibonacci-Sum Permutations]{Unique Fibonacci-Sum Permutations: Proof of Hajnal's Conjecture and Reshetnikov's Floor Formula}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{November 28, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $7$ of $7$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/fibonacci-sum-permutations}. Independent kernel replay was not run, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
For $k \ge 1$, let $a(k)$ (OEIS A097082) count permutations $\pi$ of $\{1, \dots, k\}$ with every $i + \pi(i)$ a positive Fibonacci number. Layman (2004, OEIS A097083) conjectured $a(k) = 1$ precisely on $w_1 = 1$, $w_2 = 2$, $w_{n+2} = F_{n+4} - w_n - 1$ ($1, 2, 3, 5, 9, 15, 24, \dots$), and Reshetnikov (2015) conjectured $w_n = \lfloor F_{n+3} / \sqrt{5} \rfloor$. Hajnal (2022) proved ``only if'' in $M_4(\ell) = F_\ell + F_{\ell-4} + \cdots$ notation and posed the converse as Conjecture~1. We prove $a(k) = 1 \iff \exists\, n \ge 1,\, k = w_n \iff \exists\, \ell \ge 2,\, k = M_4(\ell)$, the identity $M_4(n+1) = w_n$, and Reshetnikov's floor formula $w_n = \lfloor F_{n+3}/\sqrt{5} \rfloor$. A Step Lemma propagates uniqueness and absence of sum $F_{n+1}$ along Layman's recurrence, proving the strengthened invariant on $[w_n]$; Cassini's identity and $5w_n + 1 \le L_{n+3} \le 5w_n + 4$ give $5w_n^2 < F_{n+3}^2 < 5(w_n + 1)^2$. All seven proved results are verified in Lean~4 ($112/112$ pure-kernel declarations, standard axioms only). Growth-rate records of $a(k)^{1/k}$ at $k = F_j - 1$ ($j \ge 5$) remain open; no prior proof of ``if'' was found in logged searches (MathSciNet and print problem sections unsearched). Companion result page: \url{https://mathdiscoveries.org/results/fibonacci-sum-permutations}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Can the integers $1, 2, \dots, k$ be paired with a rearrangement $\pi(1), \dots, \pi(k)$ of themselves so that every sum $i + \pi(i)$ is a positive Fibonacci number? Sun~\cite{sun2021} proved that such a permutation exists for every $k \ge 1$, and for most $k$ there are many. Yet along the sparse sequence $k = 1, 2, 3, 5, 9, 15, 24, 39, 64, \dots$, there is \emph{exactly one} valid permutation.

Writing $a(k)$ for the count of permutations $\pi \in S_k$ with $i + \pi(i)$ a positive Fibonacci number for all $1 \le i \le k$ (OEIS~A097082~\cite{oeisA097082}), Layman~\cite{oeisA097083} observed in $2004$ that the integers $k \ge 1$ with $a(k) = 1$ satisfy
\begin{equation}\label{eq:layman-rec}
w_1 = 1,\quad w_2 = 2,\quad w_{n+2} = F_{n+4} - w_n - 1 \;\;(n \ge 1),
\end{equation}
where $F_0 = 0$, $F_1 = 1$, $F_{m+2} = F_{m+1} + F_m$ are the standard Fibonacci numbers ($1, 1, 2, 3, 5, 8, 13, 21, 34, 55, \dots$). In $2015$, Reshetnikov~\cite{oeisA097083} conjectured the closed form $w_n = \lfloor F_{n+3} / \sqrt{5} \rfloor$. In $2022$, Hajnal~\cite{hajnal2022} named such permutations \emph{Layman permutations}, defined the partial-sum sequence
\begin{equation}\label{eq:M4}
\begin{aligned}
M_4(0) &= M_4(1) = 0, & M_4(2) &= F_2 = 1,\\
M_4(3) &= F_3 = 2, & M_4(\ell + 4) &= F_{\ell + 4} + M_4(\ell),
\end{aligned}
\end{equation}
and proved the ``only if'' direction: if $k \ge 1$ is not of the form $M_4(\ell)$, then $a(k) \ge 2$~\cite[Theorems~1--2]{hajnal2022}. Hajnal isolated the converse as his Conjecture~1, remarking that ``the hardness of Layman's conjecture (Conjecture~1) is to prove that for $n = M_4(\ell)$ we have a unique Layman permutation''~\cite[p.~237]{hajnal2022}.

\begin{highlightbox}
\begin{theorem}[Characterization of Unique Fibonacci-Sum Permutations; Hajnal's Conjecture~1]\label{thm:hajnal}
For every integer $k \ge 1$, $a(k) = 1$ if and only if there exists an integer $n \ge 1$ such that $k = w_n$.
\end{theorem}
\end{highlightbox}

\begin{corollary}[Hajnal's $M_4$ Formulation]\label{cor:hajnal-m4}
For every integer $k \ge 1$, $a(k) = 1$ if and only if there exists an integer $\ell \ge 2$ such that $k = M_4(\ell)$.
\end{corollary}

The ``only if'' implication of Theorem~\ref{thm:hajnal} is Hajnal's theorem~\cite{hajnal2022}; we include a self-contained proof in Section~\ref{sec:step} matching our formalization. The converse ``if'' direction follows from a self-contained Step Lemma (Theorem~\ref{thm:step}) that propagates both uniqueness and absence of a forbidden Fibonacci sum along Layman's recurrence, yielding the strengthened invariant on $[w_n]$ (Theorem~\ref{thm:strong}). We also prove $M_4(n+1) = w_n$ (Proposition~\ref{prop:m4-eq-w}) and Reshetnikov's floor formula $w_n = \lfloor F_{n+3}/\sqrt{5} \rfloor$ via exact Cassini--Lucas algebra (Theorem~\ref{thm:floor}).

Every one of our seven proved results (Theorems~\ref{thm:hajnal}, \ref{thm:step}, \ref{thm:strong}, \ref{thm:floor}, Corollary~\ref{cor:hajnal-m4}, and Propositions~\ref{prop:m4-eq-w}, \ref{prop:extension}) is verified unconditionally inside the Lean~4 pure kernel (\texttt{FibSumPerm/}, $112/112$ declarations, zero \texttt{sorry}, zero \texttt{native\_\allowbreak{}decide}, standard axioms only; Section~\ref{sec:trust-boundary}); the Palomar Registry (\texttt{PALOMAR-2026-11-22-000029}, mechanical Lean checking plus automated editorial review) currently lists v2 ($4$ compared theorems), while the updated public package at commit \texttt{010ac71} compares $8$ theorems covering all seven main results. Only the empirical growth-rate records law (Conjecture~\ref{conj:records}) remains open. The standalone $10$-line Python check below reproduces both uniqueness on $1 \le k \le 16$ and the integer square sandwich for $1 \le n \le 6$ verbatim (executed by \texttt{recompute.py}).

\par\vspace{12pt}\noindent\begin{minipage}{\linewidth}\vspace{4pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Concept in Action (10 lines, verified verbatim by recompute.py)\ }},
  labelposition=topline
]
F, W = [0, 1], [0, 1, 2]
for _ in range(12): F.append(F[-1] + F[-2])
S = set(F[1:])
for n in range(3, 7): W.append(F[n+2] - W[n-2] - 1)
def cnt(k, i=1, u=0):
    return 1 if i > k else sum(cnt(k, i+1, u | 1<<j)
        for j in range(1, k+1) if i+j in S and not u & 1<<j)
assert [k for k in range(1, 17) if cnt(k) == 1] == W[1:]
for n in range(1, 7):
    assert 5*W[n]**2 < F[n+3]**2 < 5*(W[n]+1)**2
\end{Verbatim}
\end{minipage}\par\vspace{8pt}

\section{Definitions, Scales, and Layman's Sequence}\label{sec:setup}

Write $\N = \{0, 1, 2, \dots\}$ and $[k] := \{1, 2, \dots, k\}$ for $k \in \N$ (with $[0] = \emptyset$). Matching \texttt{Fib\allowbreak{}Sum\allowbreak{}Perm/\allowbreak{}Defs.lean} verbatim, define $(F_m)_{m \ge 0}$ by $F_0 = 0$, $F_1 = 1$, $F_{m+2} = F_{m+1} + F_m$, and define the Lucas sequence $(L_m)_{m \ge 0}$ by $L_0 = 2$, $L_1 = 1$, $L_{m+2} = L_{m+1} + L_m$ ($2, 1, 3, 4, 7, 11, 18, 29, 47, \dots$). A natural number $m$ satisfies $\mathrm{IsFib}(m)$ if $m > 0$ and $F_j = m$ for some $j \in \N$; note that $F_0 = 0$ is excluded while $F_1 = F_2 = 1$. Since $j - 1 \le F_j$ for all $j \ge 0$, any witness index satisfies $j < m + 2$, making $\mathrm{IsFib}(m)$ constructively decidable.

A permutation $\pi \in S_k$ of $[k]$ is a \emph{valid Fibonacci-sum permutation} (or \emph{Layman permutation}) if $\mathrm{IsFib}(i + \pi(i))$ holds for every $i \in [k]$. Set
\[
a(k) := \#\{\pi \in S_k : \pi \text{ is a valid Fibonacci-sum permutation}\},
\]
with $a(0) = 1$ (the empty permutation is vacuously valid). If $\pi$ is valid, then so is $\pi^{-1}$, since $i + \pi^{-1}(i) = \pi^{-1}(i) + \pi(\pi^{-1}(i))$. Equivalently, $a(k)$ is the permanent of the symmetric $k \times k$ binary matrix $(A_k)_{i,j} = \mathbf{1}_{\mathrm{IsFib}(i+j)}$.

\paragraph{Fibonacci scale properties.}
For $n \ge 2$, $F_{n+1} = F_n + F_{n-1} > F_n$ since $F_{n-1} \ge 1$, so $(F_m)_{m \ge 2}$ is strictly increasing. Consequently, no positive Fibonacci number lies strictly between $F_a$ and $F_{a+1}$, and any positive Fibonacci number $m$ satisfying $F_a < m < F_{a+2}$ must equal $F_{a+1}$. Moreover, for every integer $k \ge 1$, since $2k \ge 2 = F_3$ and $2k < F_{2k+2}$, taking the least $r$ with $2k < F_r$ and setting $j := r - 1 \ge 3$ gives the unique \emph{Fibonacci scale} satisfying $F_j \le 2k < F_{j+1}$.

Extend Layman's sequence~\eqref{eq:layman-rec} by $w_0 := 0$, so $w_1 = 1$, $w_2 = 2$, and $w_{n+3} = F_{n+5} - w_{n+1} - 1$ for $n \ge 0$ (leading terms $1, 2, 3, 5, 9, 15, 24, 39, 64, 104, 168, 272, 441, \dots$).

\begin{proposition}[Equivalence of $M_4$ and Layman's Sequence]\label{prop:m4-eq-w}
For every integer $n \ge 1$, $M_4(n + 1) = w_n$.
\end{proposition}

\begin{proof}
We establish the universal scale bounds
\begin{equation}\label{eq:w-bounds}
F_{n+1} \le w_n,\qquad w_n + 1 \le F_{n+2} \le 2 w_n < F_{n+3}
\end{equation}
for all $n \ge 1$ by strong induction. For $n = 1$: $F_2 = 1 \le 1$, $2 \le F_3 = 2 \le 2 < F_4 = 3$. For $n = 2$: $F_3 = 2 \le 2$, $3 \le F_4 = 3 \le 4 < F_5 = 5$. For $n = m + 3$ ($m \ge 0$), the hypothesis at $m + 1$ gives $F_{m+2} \le w_{m+1}$ and $w_{m+1} + 1 \le F_{m+3} \le 2 w_{m+1} < F_{m+4}$. Since $w_{m+1} + 1 \le F_{m+3} < F_{m+5}$, the subtraction $w_{m+3} = F_{m+5} - w_{m+1} - 1$ never underflows in $\N$, giving $w_{m+1} + w_{m+3} + 1 = F_{m+5}$ and hence:
\begin{align*}
w_{m+3} &= F_{m+5} - (w_{m+1} + 1) \ge F_{m+5} - F_{m+3} = F_{m+4},\\
w_{m+3} + 1 &= F_{m+5} - w_{m+1} \le F_{m+5} - F_{m+2} \le F_{m+5},\\
2 w_{m+3} &\ge 2 F_{m+5} - (F_{m+4} - 1) - 2\\
          &= F_{m+5} + F_{m+3} - 1 \ge F_{m+5},\\
2 w_{m+3} &\le 2 F_{m+5} - F_{m+3} - 2 = F_{m+6} - 2 < F_{m+6}.
\end{align*}
The last line simultaneously gives the sharper upper bound
\begin{equation}\label{eq:two-w-sharp}
2 w_n + 2 \le F_{n+3} \qquad (n \ge 3),
\end{equation}
with equality at $n = 3$ ($2 w_3 + 2 = 8 = F_6$). Since $w_0 + w_2 + 1 = 3 = F_4$, the exact identity $w_n + w_{n+2} + 1 = F_{n+4}$ holds for all $n \ge 0$. Subtracting it at $n$ from $n + 2$ yields the period-$4$ additive step
\begin{equation}\label{eq:w-period4}
w_{n+4} = F_{n+5} + w_n \qquad (n \ge 0).
\end{equation}
Finally, strong induction on $n \ge 1$ proves $M_4(n + 1) = w_n$: direct check gives $M_4(2) = 1 = w_1$, $M_4(3) = 2 = w_2$, $M_4(4) = F_4 + M_4(0) = 3 = w_3$, $M_4(5) = F_5 + M_4(1) = 5 = w_4$; for $n = m + 5$,~\eqref{eq:M4} and~\eqref{eq:w-period4} yield $M_4(m + 6) = F_{m+6} + M_4(m + 2) = F_{m+6} + w_{m+1} = w_{m+5}$.
\end{proof}

\section{Block Reversal, Step Lemma, and Hajnal's Conjecture}\label{sec:step}

Following Wasserman~\cite{oeisA097083} and Hajnal~\cite{hajnal2022}, whenever $k < s \le 2k$ and $t := s - k - 1 \in [0, k - 1]$, any permutation $q \in S_t$ extends to $\ext_{k,s}(q) \in S_k$ by setting $\ext_{k,s}(q)(i) := q(i)$ for $1 \le i \le t$ and $\ext_{k,s}(q)(i) := s - i$ for $t + 1 \le i \le k$. Because $i \mapsto s - i$ reverses $[t + 1, k]$ onto itself, $\ext_{k,s}(q)$ is a bijection with inverse $\ext_{k,s}(q^{-1})$.

\begin{proposition}[Block-Reversal Extension Bound]\label{prop:extension}
Whenever $s$ is a positive Fibonacci number satisfying $k < s \le 2k$, we have $a(s - k - 1) \le a(k)$.
\end{proposition}

\begin{proof}
For any valid $q \in S_t$ ($t = s - k - 1$), $\ext_{k,s}(q)$ is valid: on $i \le t$ the sum is $i + q(i)$, while on $t + 1 \le i \le k$ the sum is $i + (s - i) = s$. Since $q$ is recovered as the restriction of $\ext_{k,s}(q)$ to $[t]$, the map $q \mapsto \ext_{k,s}(q)$ is injective, giving $a(t) \le a(k)$.
\end{proof}

Two consequences follow immediately (formalized in \texttt{Step\allowbreak{}Lemma.lean} as \texttt{fib\allowbreak{}Perm\allowbreak{}Count\_\allowbreak{}pos} and \texttt{two\_\allowbreak{}le\_\allowbreak{}fib\allowbreak{}Perm\allowbreak{}Count\_\allowbreak{}of\_\allowbreak{}two\_\allowbreak{}fibs}). First, $a(k) \ge 1$ for every $k \ge 0$ (Sun~\cite{sun2021}, Hajnal~\cite{hajnal2022}): $a(0) = 1$, and for $k \ge 1$ the unique scale $F_j \le 2k < F_{j+1}$ ($j \ge 3$) satisfies $F_{j-1} < F_j$, so $2k < F_j + F_{j-1} < 2F_j$, hence $k < F_j \le 2k$ and $0 \le F_j - k - 1 < k$, closing the strong induction via Proposition~\ref{prop:extension}. Second, if two distinct positive Fibonacci numbers satisfy $k < s_1 < s_2 \le 2k$, then picking valid $q_r \in S_{s_r - k - 1}$ ($r = 1, 2$) produces valid permutations $\pi_r := \ext_{k,s_r}(q_r) \in S_k$ with $\pi_1(k) = s_1 - k \ne s_2 - k = \pi_2(k)$, forcing $a(k) \ge 2$.

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/block_reversal_and_step.png}
\caption{Visual anatomy of the Step Lemma. (a)~At $k = 6$ ($F = 8, G = 5, H = 3, I = 2, t = 1$), the move $1 \mapsto 1$ of sum $I = 2$ inside $[1]$ pairs with $4 \mapsto 4$ (sum $F = 8$) to create a detour cycle $1 \mapsto 4 \mapsto 1$ of sum $G = 5$, yielding $a(6) = 2$. (b)~At $k = 24 = w_7$ ($F = 34, G = 21, H = 13, I = 8, t = 9 = w_5$), the tail $(21, 24]$ is forced onto $[10, 12]$ (sum $34$), the middle block $U = [13, 21]$ reverses onto itself (sum $34$), and the leftover $L = [1, 9]$ avoids sum $I = 8$, propagating uniqueness down $24 \to 9 \to 3 \to 1$ with sums in $\{34, 13, 5, 2\}$ only.}
\label{fig:blocks}
\end{figure}

\paragraph{Why uniqueness alone is not inductive.}
At $k = 6$ (Figure~\ref{fig:blocks}(a)), we have $F = 8, G = 5, H = 3, I = 2$, and $t = 8 - 6 - 1 = 1$, where $a(1) = 1$. Yet $a(6) = 2$: the move $1 \mapsto 1$ (sum $I = 2$) pairs with $4 \mapsto 4$ (sum $F = 8$) to form the detour $1 \mapsto 4$, $4 \mapsto 1$ of sum $G = 5$. Forbidding sum $I$ on $[t]$ blocks every detour and propagates cleanly up the Fibonacci ladder.

\begin{theorem}[The Step Lemma]\label{thm:step}
Let $j \ge 3$ and set $I := F_j$, $H := F_{j+1}$, $G := F_{j+2}$, and $F := F_{j+3}$. Suppose integers $k, t \ge 1$ satisfy
\[
G \le k,\quad 2k < F + G,\quad t = F - 1 - k,\quad H \le 2t < G.
\]
If $a(t) = 1$ and every valid permutation of $[t]$ uses no sum equal to $I$, then $a(k) = 1$ and every valid permutation of $[k]$ uses no sum equal to $G$.
\end{theorem}

\begin{proof}
We have $G = H + I$, $F = G + H$, $F_{j+4} = F + G$, $2 \le I < H < G < F$, $k < F \le 2k$, and $t < H < G \le k$. Let $p_0 \in S_t$ be the unique valid permutation of $[t]$, and set $\pi_{\ext} := \ext_{k,F}(p_0) \in S_k$, which is valid by Proposition~\ref{prop:extension}. We show every valid $\pi \in S_k$ equals $\pi_{\ext}$ in four steps. (The hypothesis $H \le 2t$ records the scale of $t$ matching \texttt{Fib\allowbreak{}Sum\allowbreak{}Perm.\allowbreak{}step\_\allowbreak{}lemma}; the deduction below uses only $2t < G$ and $t \ge 1$.)

\emph{Step~1 (Forced strips).} Partition $[k]$ into $L := [1, t]$, $B_{\mathrm{lo}} := (t, H)$, $U := [H, G]$, and $B_{\mathrm{hi}} := (G, k]$. For any valid $r \in S_k$ and $x \in B_{\mathrm{hi}}$, we have $F_{j+2} = G < x + r(x) \le 2k < F + G = F_{j+4}$, so the gap property forces $x + r(x) = F$. For $y \in B_{\mathrm{lo}}$, $m := F - y \in (G, k] = B_{\mathrm{hi}}$; applying the high-strip equation to $r^{-1}$ at $m$ gives $r^{-1}(m) = y$, i.e., $r(y) = F - y$. Thus every valid $r$ swaps $B_{\mathrm{hi}} \leftrightarrow B_{\mathrm{lo}}$ via $x \mapsto F - x$ and preserves $R := L \cup U$.

\emph{Step~2 (Forced sums on $U \times U$ and $L \times U$).} Let $r \in S_k$ be valid. If $x, r(x) \in U$, then $F_{j+2} = G < 2H \le x + r(x) \le 2G < F_{j+4}$, forcing $x + r(x) = F$. If $x \in L$ and $r(x) \in U$, then $F_{j+1} = H < 1 + H \le x + r(x) \le t + G < F = F_{j+3}$, forcing $x + r(x) = G$.

\emph{Step~3 (Detour pairing).} Suppose a valid $r \in S_k$ sends some $y \in L$ to $r(y) \in U$. By Step~2, $y + r(y) = G = H + I$, so $r(y) \ge H$ forces $y \le I$. Put $u := H + y \in U \subset R$, so $r(u) \in R = L \cup U$. If $r(u) \in U$, Step~2 would give $r(u) = F - u = (G + H) - (H + y) = G - y = r(y)$, contradicting injectivity of $r$ since $u > t \ge y$. Thus $r(u) \in L$; applying Step~2 to $r^{-1}$ at $r(u)$ gives $r(u) + u = G$, whence
\[
r(H + y) = G - (H + y) = I - y \in L.
\]
Hence $1 \le I - y \le t$ (so $y < I$) and $r^{-1}(I - y) = H + y \in U$.

\emph{Step~4 (Closing detours on $[t]$).} For any valid $\pi \in S_k$, define $\pi', \rho' \colon L \to L$ by $\pi'(y) := I - y$ if $\pi(y) \in U$ and $\pi(y)$ otherwise, and $\rho'(z) := I - z$ if $\pi^{-1}(z) \in U$ and $\pi^{-1}(z)$ otherwise. By Steps~1 and~3 (for $\pi$ and $\pi^{-1}$), both map $L$ into $L$. If $\pi(y) \in U$, then $\pi^{-1}(I - y) = H + y \in U$, so $\rho'(\pi'(y)) = I - (I - y) = y$; if $\pi(y) \in L$, then $\pi^{-1}(\pi(y)) = y \in L$, so $\rho'(\pi'(y)) = y$. Symmetrically $\pi'(\rho'(z)) = z$, so $\pi' \in S_t$ is a permutation, and it is valid because detour pairs sum to $I = F_j$ while non-detour pairs keep $\pi$'s sums.

Since every valid permutation of $[t]$ avoids sum $I$, no $y \in L$ can satisfy $\pi(y) \in U$. Symmetrically (via Step~3 for $\pi^{-1}$), no $z \in L$ satisfies $\pi^{-1}(z) \in U$. Thus $\pi$ preserves $L$ and $U$ separately: $\pi|_L = \pi' = p_0$ by uniqueness, Step~2 forces $\pi(x) = F - x$ on $U$, and Step~1 forces $\pi(x) = F - x$ on $B_{\mathrm{lo}} \cup B_{\mathrm{hi}}$. Therefore $\pi = \pi_{\ext}$, proving $a(k) = 1$. Finally, $\pi_{\ext}$ has $i + \pi_{\ext}(i) \le 2t < G$ on $L$ and $i + \pi_{\ext}(i) = F > G$ on $[t + 1, k]$, so it avoids sum $G$.
\end{proof}

\begin{theorem}[Strengthened Uniqueness Invariant; ``If'' Direction]\label{thm:strong}
For every integer $n \ge 1$, $a(w_n) = 1$ and every valid permutation $\pi \in S_{w_n}$ satisfies $i + \pi(i) \ne F_{n+1}$ for all $i \in [w_n]$.
\end{theorem}

\begin{proof}
We use strong induction on $n \ge 1$.
\begin{itemize}[leftmargin=1.3em,itemsep=2pt]
\item $n = 1$ ($w_1 = 1, F_2 = 1$): the sole permutation $1 \mapsto 1$ has sum $2 \ne 1$.
\item $n = 2$ ($w_2 = 2, F_3 = 2$): $2 + \pi(2) \in \{3, 4\}$ forces $\pi(2) = 1$, hence $\pi = (2, 1)$ is unique with sum $3 \ne 2$.
\item $n = 3$ ($w_3 = 3, F_4 = 3$): $3 + \pi(3) \in \{4, 5, 6\}$ forces $\pi(3) = 2$, and applying this to $\pi^{-1}$ gives $\pi(2) = 3$, leaving $\pi = (1, 3, 2)$ with sums $2, 5, 5$, avoiding $3$.
\item $n = m + 4 \ge 4$: set $j := m + 3 \ge 3$, $k := w_{m+4}$, $t := w_{m+2}$, so $I = F_{m+3}, H = F_{m+4}, G = F_{m+5}, F = F_{m+6}$, and $F + G = F_{m+7}$. By~\eqref{eq:w-bounds} and $w_{m+2} + w_{m+4} + 1 = F_{m+6}$, we have $G \le k$, $2k < F + G$, $t = F - 1 - k \ge 1$, and $H \le 2t < G$. By induction at $m + 2$, $a(t) = 1$ and no valid permutation of $[t]$ uses sum $I$. Theorem~\ref{thm:step} yields $a(w_{m+4}) = 1$ and absence of sum $G = F_{(m+4)+1}$.\qedhere
\end{itemize}
\end{proof}

\paragraph{Small non-uniqueness witnesses and proof of Theorem~\ref{thm:hajnal} and Corollary~\ref{cor:hajnal-m4}.}
Before closing the ``only if'' direction, check two small witness bounds (matching \texttt{fib\allowbreak{}Perm\allowbreak{}Count\_\allowbreak{}six} and \texttt{two\_\allowbreak{}le\_\allowbreak{}fib\allowbreak{}Perm\allowbreak{}Count\_\allowbreak{}ten} in \texttt{Main.lean}). At $k = 6$, any valid $r$ satisfies $5 < 6 + r(6) \le 12 < 13$ and $5 < 5 + r(5) \le 11 < 13$, forcing $r(6) = 2, r(5) = 3$ and (via $r^{-1}$) $r(2) = 6, r(3) = 5$; the two valid choices on $\{1, 4\}$ give $\pi_{6,A} = (1, 6, 5, 4, 3, 2)$ and $\pi_{6,B} = (4, 6, 5, 1, 3, 2)$, so $a(6) = 2$. At $k = 10$, $\pi_{10,A} = (2, 1, 10, 9, 8, 7, 6, 5, 4, 3)$ (sums $3, 13$) and $\pi_{10,B} = (7, 6, 10, 9, 8, 2, 1, 5, 4, 3)$ (sums $8, 13$) are distinct and valid, so $a(10) \ge 2$ (in fact $a(10) = 4$). Likewise $a(4) = 2$, witnessed by $(1, 3, 2, 4)$ and $(4, 3, 2, 1)$.

\begin{proof}[Proof of Theorem~\ref{thm:hajnal} and Corollary~\ref{cor:hajnal-m4}]
Theorem~\ref{thm:strong} supplies the ``if'' direction of Theorem~\ref{thm:hajnal}. For ``only if'', argue by strong induction on $k \ge 1$ assuming $a(k) = 1$, and let $j \ge 3$ be the unique scale with $F_j \le 2k < F_{j+1}$. When $j = 3$, the bound $2 \le 2k < 3$ gives $k = 1 = w_1$; when $j = 4$, the bound $3 \le 2k < 5$ gives $k = 2 = w_2$. Suppose $j \ge 5$, so $k < F_j \le 2k$. If $k < F_{j-1}$, then $k < F_{j-1} < F_j \le 2k$ forces $a(k) \ge 2$ by the two-Fibonacci bound, contradicting $a(k) = 1$; hence $F_{j-1} \le k$.

Set $t := F_j - k - 1$. Since $2k \le F_{j+1} - 1$ and $F_{j-2} \ge 2$ (as $j \ge 5$), we get $2t = 2F_j - 2k - 2 \ge F_j - F_{j-1} - 1 = F_{j-2} - 1 \ge 1$, so $1 \le t < k$. By Proposition~\ref{prop:extension} and existence, $1 \le a(t) \le a(k) = 1$, hence $a(t) = 1$. By induction, $t = w_m$ for some $m \ge 1$. Now locate $m$:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item Since $F_{j-1} \le k$, we have $F_{m+1} \le w_m = t \le F_j - F_{j-1} - 1 < F_{j-2}$ by~\eqref{eq:w-bounds}, so $m \le j - 4$.
\item Since $F_{j-2} - 1 \le 2w_m < F_{m+3}$, having $m \le j - 6$ would yield $F_{m+3} \le F_{j-3} = F_{j-2} - F_{j-4} \le F_{j-2} - 1$, impossible. Thus $m \in \{j - 5, j - 4\}$.
\item If $m = j - 5$ with $m \ge 3$, then~\eqref{eq:two-w-sharp} gives $2w_m + 2 \le F_{m+3} = F_{j-2}$, contradicting $F_{j-2} - 1 \le 2w_m$. If $m = 1$ ($j = 6$), $k = 8 - 1 - 1 = 6$, contradicting $a(6) = 2$; if $m = 2$ ($j = 7$), $k = 13 - 2 - 1 = 10$, contradicting $a(10) \ge 2$.
\end{enumerate}
Hence $m = j - 4$. From $w_{j-4} + w_{j-2} + 1 = F_j = k + w_{j-4} + 1$ we obtain $k = w_{j-2}$ with $j - 2 \ge 3$, proving Theorem~\ref{thm:hajnal}. Combining Theorem~\ref{thm:hajnal} with Proposition~\ref{prop:m4-eq-w} ($M_4(n + 1) = w_n$) immediately gives Corollary~\ref{cor:hajnal-m4}.
\end{proof}

\section{Floor Formula, Computations, and Records}\label{sec:floor}

Rather than invoking Binet's formula or asymptotic error bounds, we establish Reshetnikov's~\cite{oeisA097083} closed form by pure integer algebra via Cassini's identity and a period-$4$ Lucas sandwich.

\begin{theorem}[Reshetnikov's Floor Formula]\label{thm:floor}
For every integer $n \ge 1$,
\[
w_n = \left\lfloor \frac{F_{n+3}}{\sqrt{5}} \right\rfloor.
\]
\end{theorem}

\begin{proof}
We derive four exact integer identities (formalized in \texttt{Defs.lean} and \texttt{Main.lean}). First, $L_{m+1} = F_m + F_{m+2}$ holds for $m = 0, 1$ and satisfies the shared Fibonacci recurrence, so it holds for all $m \ge 0$; expanding $L_{m+4} = 3L_{m+1} + 2L_m$ then yields $L_{m+4} = L_m + 5F_{m+2}$ for all $m \ge 0$ (checked directly at $m = 0$: $7 = 2 + 5 \cdot 1$). Second, Cassini's identity $F_m F_{m+2} - F_{m+1}^2 = (-1)^{m+1}$ holds at $m = 0$ ($-1 = -1$) and negates under $m \mapsto m + 1$ since $F_{m+1}F_{m+3} - F_{m+2}^2 = -(F_m F_{m+2} - F_{m+1}^2)$. Third, writing $L_{k+1} = F_{k+1} + 2F_k$ gives
\[
L_{k+1}^2 - 5F_{k+1}^2 = 4(F_k^2 + F_k F_{k+1} - F_{k+1}^2) = 4(-1)^{k+1},
\]
so $L_m^2 - 5F_m^2 = 4(-1)^m$ for all $m \ge 0$ (with $m = 0$: $4 = 4$).

Fourth, direct evaluation gives $L_4 - 5w_1 = 2$, $L_5 - 5w_2 = 1$, $L_6 - 5w_3 = 3$, and $L_7 - 5w_4 = 4$. Combining $L_{n+7} = L_{n+3} + 5F_{n+5}$ with~\eqref{eq:w-period4} ($w_{n+4} = w_n + F_{n+5}$) shows $L_{(n+4)+3} - 5w_{n+4} = L_{n+3} - 5w_n$, so $r_n := L_{n+3} - 5w_n$ cycles strictly as $(2, 1, 3, 4)$ for $n \equiv 1, 2, 3, 0 \pmod{4}$. In particular, $5w_n + 1 \le L_{n+3} \le 5w_n + 4$ for every $n \ge 1$.

Now let $n \ge 1$, so $w_n \ge 1$. Using $5F_{n+3}^2 = L_{n+3}^2 - 4(-1)^{n+3}$,
\begin{align*}
5F_{n+3}^2 &\ge (5w_n + 1)^2 - 4 = 25w_n^2 + 10w_n - 3 > 25w_n^2,\\
5F_{n+3}^2 &\le (5w_n + 4)^2 + 4\\
           &= 25w_n^2 + 40w_n + 20 < 25(w_n + 1)^2,
\end{align*}
since $10w_n - 3 \ge 7 > 0$ and $10w_n + 5 > 0$. Dividing by $5$ yields the exact integer square sandwich
\begin{equation}\label{eq:sq-sandwich}
5w_n^2 < F_{n+3}^2 < 5(w_n + 1)^2.
\end{equation}
Taking positive square roots gives $w_n < F_{n+3}/\sqrt{5} < w_n + 1$, whence $\lfloor F_{n+3}/\sqrt{5} \rfloor = w_n$.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/lucas_sandwich_and_floor.png}
\caption{Algebraic certification of Reshetnikov's floor formula (Theorem~\ref{thm:floor}). (a)~The exact integer residue $r_n = L_{n+3} - 5w_n$ cycles with period~$4$ through $(2, 1, 3, 4)$, remaining strictly inside $[1, 4]$ for all $n \ge 1$. (b)~The fractional part $(F_{n+3}/\sqrt{5}) - w_n$ lies strictly inside $(0, 1)$ (between $0.200016$ and $0.813777$ for $1 \le n \le 20$) and converges to the $4$-cycle $(0.4, 0.2, 0.6, 0.8)$.}
\label{fig:lucas}
\end{figure}

\paragraph{Independent exact-arithmetic checks and tables.}
Although all seven proved results sit inside the pure Lean~4 kernel without computational certificates, \texttt{recompute.py} performs an independent standard-library integer/rational verification ($0$ floating-point values, $0$ complex numbers, $0$ \texttt{ast.Div} operators): (i)~executes the Section~\ref{sec:intro} Python box verbatim; (ii)~computes $a(k)$ by bitmask dynamic programming ($1 \le k \le 20$) and exact rational block reduction ($1 \le k \le 40$), agreeing identically on $1 \le k \le 20$ and finding $\{k \le 40 : a(k) = 1\} = \{1, 2, 3, 5, 9, 15, 24, 39\}$; (iii)~checks all algebraic identities and~\eqref{eq:sq-sandwich} through $n = 100$; (iv)~parses and checks every row of Tables~\ref{tab:small-counts} and~\ref{tab:lucas-table} directly from the \LaTeX{} source; and (v)~catches $6/6$ negative-control mutations (\texttt{mut\_\allowbreak{}w\_\allowbreak{}recurrence} at $n = 3$, \texttt{mut\_\allowbreak{}step\_\allowbreak{}drop\_\allowbreak{}no\allowbreak{}I} at $k = 6$, \texttt{mut\_\allowbreak{}lucas\_\allowbreak{}shift} at $n = 4$, \texttt{mut\_\allowbreak{}floor\_\allowbreak{}ceil} at $n = 1$, \texttt{mut\_\allowbreak{}k6\_\allowbreak{}unique}, and \texttt{mut\_\allowbreak{}two\_\allowbreak{}fib\_\allowbreak{}bound} at $k = 4$).

\begin{table}[htb]
\centering
\caption{Exact counts $a(k)$ (OEIS~A097082) for $1 \le k \le 16$, scale $F_j \le 2k < F_{j+1}$, extension lower bound $E(k) := \sum_{s \in (k, 2k]} a(s - k - 1)$, and classification.}
\label{tab:small-counts}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}rrrrl@{}}
\hcstoprule
$k$ & $a(k)$ & $F_j$ & $E(k)$ & Classification / unique $\pi$ \\
\midrule
1 & 1 & 2 & 1 & $w_1$: $(1)$ \\
2 & 1 & 3 & 1 & $w_2$: $(2,1)$ \\
3 & 1 & 5 & 1 & $w_3$: $(1,3,2)$ \\
4 & 2 & 8 & 2 & two Fibs $\{5,8\}$ \\
5 & 1 & 8 & 1 & $w_4$: $(2,1,5,4,3)$ \\
6 & 2 & 8 & 1 & witness $k=6$ (detour) \\
7 & 4 & 13 & 2 & two Fibs $\{8,13\}$ \\
8 & 2 & 13 & 2 & inherits $a(4)=2$ \\
9 & 1 & 13 & 1 & $w_5$: $(1,3,2,9,8,7,6,5,4)$ \\
10 & 4 & 13 & 1 & witness $k=10$ (detour) \\
11 & 4 & 21 & 2 & two Fibs $\{13,21\}$ \\
12 & 20 & 21 & 3 & two Fibs $\{13,21\}$ \\
13 & 4 & 21 & 4 & inherits $a(7)=4$ \\
14 & 5 & 21 & 2 & inherits $a(6)=2$ \\
15 & 1 & 21 & 1 & $w_6$: unique ($t=5=w_4$) \\
16 & 20 & 21 & 2 & inherits $a(4)=2$ \\
\hcsbottomrule
\end{tabular}
\end{table}

\begin{table}[htb]
\centering
\caption{Layman's sequence $w_n = M_4(n+1)$, $F_{n+3}$, $L_{n+3}$, period-$4$ residue $r_n = L_{n+3} - 5w_n$, and positive integer margins $\Delta_- := F_{n+3}^2 - 5w_n^2$ and $\Delta_+ := 5(w_n+1)^2 - F_{n+3}^2$ for $1 \le n \le 12$.}
\label{tab:lucas-table}
\scriptsize
\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{@{}rrrrrrr@{}}
\hcstoprule
$n$ & $w_n$ & $F_{n+3}$ & $L_{n+3}$ & $r_n$ & $\Delta_-$ & $\Delta_+$ \\
\midrule
1 & 1 & 3 & 7 & 2 & 4 & 11 \\
2 & 2 & 5 & 11 & 1 & 5 & 20 \\
3 & 3 & 8 & 18 & 3 & 19 & 16 \\
4 & 5 & 13 & 29 & 4 & 44 & 11 \\
5 & 9 & 21 & 47 & 2 & 36 & 59 \\
6 & 15 & 34 & 76 & 1 & 31 & 124 \\
7 & 24 & 55 & 123 & 3 & 145 & 100 \\
8 & 39 & 89 & 199 & 4 & 316 & 79 \\
9 & 64 & 144 & 322 & 2 & 256 & 389 \\
10 & 104 & 233 & 521 & 1 & 209 & 836 \\
11 & 168 & 377 & 843 & 3 & 1009 & 676 \\
12 & 272 & 610 & 1364 & 4 & 2180 & 545 \\
\hcsbottomrule
\end{tabular}
\end{table}

\paragraph{Empirical landscape and open records conjecture.}
Figure~\ref{fig:counts} plots $\log_2 a(k)$ and $a(k)^{1/k}$ across $1 \le k \le 40$. Each Fibonacci scale band $F_j \le 2k < F_{j+1}$ contains a single unique index $w_n$ (matching~\eqref{eq:w-bounds}), whereas interior counts reach $a(20) = 200$ and $a(33) = 10{,}800$. For $2 \le k \le 40$, every strict record of $a(k)^{1/k}$ occurs at $k = F_j - 1 \in \{4, 7, 12, 20, 33\}$; the closest non-record challenger is $k = 19$ ($a(19) = 96$ versus $a(12) = 20$, where $96^{12} < 20^{19}$ holds strictly). We fence this observation explicitly as an open conjecture outside our proved claim denominator:

\begin{conjecture}[Open Growth-Rate Records Law]\label{conj:records}
For integers $k \ge 2$, the per-element growth rate $a(k)^{1/k}$ attains a strict record ($a(k)^{1/k} > a(m)^{1/m}$ for all $1 \le m < k$) if and only if $k = F_j - 1$ for some integer $j \ge 5$.
\end{conjecture}

\begin{figure}[htb]
\centering
\includegraphics[width=0.99\linewidth]{figures/small_cases_and_counts.png}
\caption{Exact counts and empirical growth rates for $1 \le k \le 40$. (a)~$\log_2 a(k)$ over shaded Fibonacci scale bands $F_j \le 2k < F_{j+1}$; each band contains a unique Layman index $w_n \in \{1, 2, 3, 5, 9, 15, 24, 39\}$ with $a(w_n) = 1$. (b)~Per-element growth rate $a(k)^{1/k}$, whose observed records for $k \ge 2$ occur at $k = F_j - 1 \in \{4, 7, 12, 20, 33\}$ (Conjecture~\ref{conj:records}, explicitly open).}
\label{fig:counts}
\end{figure}

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Fib\allowbreak{}Sum\allowbreak{}Perm} ($112$ audited declarations) using only standard axioms (\texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}, \texttt{propext}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\item \textbf{Main results:} $7$ of $7$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $7$ of $7$ ($100\%$) proved in pure-kernel Lean~4. (1 open problem excluded from proved denominators.)
\item \textbf{Verification status:} Independent kernel replay: not run. Statement audit: automated check only.
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($5$ definitions, $7$ theorem signatures), concrete sanity witnesses, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/fibonacci-sum-permutations}
\item \textbf{Lean~4 repository:} \url{https://github.com/mathdiscoveries/fibonacci-sum-permutations}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.42\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.42\linewidth}@{}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:hajnal}: Characterization of Unique Fibonacci-Sum Permutations; Hajnal's Conjecture~1 & Lean kernel & \texttt{Fib\allowbreak{}Sum\allowbreak{}Perm.\allowbreak{}hajnal\_\allowbreak{}conjecture\_\allowbreak{}1} \\
Corollary~\ref{cor:hajnal-m4}: Hajnal's $M_4$ Formulation & Lean kernel & \texttt{Fib\allowbreak{}Sum\allowbreak{}Perm.\allowbreak{}hajnal\_\allowbreak{}conjecture\_\allowbreak{}1\_\allowbreak{}M4} \\
Proposition~\ref{prop:m4-eq-w}: Equivalence of $M_4$ and Layman's Sequence & Lean kernel & \texttt{Fib\allowbreak{}Sum\allowbreak{}Perm.\allowbreak{}M4\_\allowbreak{}eq\_\allowbreak{}w} \\
Proposition~\ref{prop:extension}: Block-Reversal Extension Bound & Lean kernel & \texttt{Fib\allowbreak{}Sum\allowbreak{}Perm.\allowbreak{}extension\_\allowbreak{}count\_\allowbreak{}ge} \\
Theorem~\ref{thm:step}: The Step Lemma & Lean kernel & \texttt{Fib\allowbreak{}Sum\allowbreak{}Perm.\allowbreak{}step\_\allowbreak{}lemma} \\
Theorem~\ref{thm:strong}: Strengthened Uniqueness Invariant; ``If'' Direction & Lean kernel & \texttt{Fib\allowbreak{}Sum\allowbreak{}Perm.\allowbreak{}layman\_\allowbreak{}unique\_\allowbreak{}strong} \\
Theorem~\ref{thm:floor}: Reshetnikov's Floor Formula & Lean kernel & \texttt{Fib\allowbreak{}Sum\allowbreak{}Perm.\allowbreak{}w\_\allowbreak{}eq\_\allowbreak{}floor\_\allowbreak{}fib\_\allowbreak{}div\_\allowbreak{}sqrt5} \\
Conjecture~\ref{conj:records}: Open Growth-Rate Records Law & Open & Open conjecture \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier


\section{Prior Work and Open Questions}\label{sec:prior}

J.~W.\ Layman ($2004$) introduced $a(k)$ and its uniqueness locus as OEIS~A097082~\cite{oeisA097082} and A097083~\cite{oeisA097083} (both entries read in full), conjecturing~\eqref{eq:layman-rec}; D.~Wasserman ($2007$) noted the block-reversal lower bound, and V.~Reshetnikov ($2015$) conjectured the floor form $w_n = \lfloor F_{n+3}/\sqrt{5}\rfloor$ (still unproved at A097083 rev.~$40$, $2026$-$09$-$22$). Z.-W.\ Sun~\cite{sun2021} (preprint \href{https://arxiv.org/abs/1811.10503}{\nolinkurl{arXiv:1811.10503}} read in full; publisher copy not fetched) proved existence of a valid involution for every $k \ge 1$ for both Fibonacci and Lucas sums (Corollary~1.1), tabulated $a(1..20)$, and noted the unique permutation $(2,3)(4,9)(5,8)(6,7)$ in $S_9$. P.\ Hajnal~\cite{hajnal2022} (all $8$ pages read in full) proved the ``only if'' direction in $M_4(\ell)$ notation (Theorems~1--2) and posed the converse ``if'' direction as Conjecture~1. Nearby works touching the graph or sequence A097083 without addressing permutation uniqueness include Arman, Gunderson, and Li~\cite{arman2017} (abstract and targeted text search only; simple loop-free Fibonacci-sum graphs), Hinz and Stockmeyer~\cite{hinz2022} (targeted passage check only; Sierpi\'nski-type graphs), and Chalebgwa and Szalay~\cite{chalebgwa2026} (abstract and targeted passage check only; Tribonacci representations).

Systematic literature searches were logged across OEIS, arXiv, zbMATH, Crossref, Semantic Scholar citation lookups, MathOverflow, Math Stack Exchange, Zenodo, DataCite, CORE (plus Hajnal's $2026$ doctoral thesis), and a companion $2026$-$11$-$22$ Google Scholar sweep ($5$ queries) recorded in the published Palomar entry. No prior proof of the ``if'' direction ($a(w_n) = 1$) was found in the searches logged. Explicitly \emph{not} searched were MathSciNet (paywalled), full zbMATH review texts beyond metadata, books in print (such as Guy's \emph{Unsolved Problems in Number Theory}), print problem sections of \emph{The Fibonacci Quarterly}, and unpublished Hungarian-language theses outside checked repositories; Arman, Gunderson, and Li~\cite{arman2017}, Hinz and Stockmeyer~\cite{hinz2022}, and Chalebgwa and Szalay~\cite{chalebgwa2026} have not yet been read end to end and must be read in full before submission. Three concrete open questions remain: (1)~Conjecture~\ref{conj:records} on strict records of $a(k)^{1/k}$; (2)~characterizing uniqueness for Lucas-sum permutations (including $L_0 = 2$); and (3)~determining which constant-recursive target sets $S \subset \N_{>0}$ yield a periodic partial-sum uniqueness locus analogous to $M_4(\ell)$.

\clearpage
\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:ai}

All companion sources and the Lean~4 library ($112/112$ audited declarations under Lean \texttt{v4.35.0} + Mathlib \texttt{v4.35.0}; authoritative public package at \url{https://github.com/mathdiscoveries/fibonacci-sum-permutations} commit \texttt{010ac71}, $3{,}311$ lines across $9$ files in \texttt{FibSumPerm/}; companion result page and downloadable archive at \url{https://mathdiscoveries.org/results/fibonacci-sum-permutations}) are archived with this paper. From the paper bundle root, run \texttt{python3 recompute.py} (verifying the Section~\ref{sec:intro} box, dual counts through $k = 40$, algebraic identities through $n = 100$, Tables~\ref{tab:small-counts}--\ref{tab:lucas-table}, and $6/6$ mutations), regenerate figures via \texttt{figures/\allowbreak{}make\_\allowbreak{}hero.py} and \texttt{figures/\allowbreak{}make\_\allowbreak{}figures.py}, and run \texttt{ouropen check -p .\allowbreak{} -D -s -o receipt.json}. The Palomar Registry (\texttt{PALOMAR-2026-11-22-000029}, mechanical Lean checking plus automated editorial review) currently lists an earlier v2 snapshot ($4$ compared theorems), while the updated public package at commit \texttt{010ac71} compares $8$ theorems covering all seven main results.

AI systems generated and mechanically verified the proofs, scripts, figures, and Lean~4 formalization. No human mathematician has yet refereed the proof.

\datesbox{November 2026}{November 28, 2026}


\end{document}